\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=152mm,height=235mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 82 — Minimum Matrix Size for Recovering Several Triangular Representations and Additive Data},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\uu}{\mathfrak u}
\newcommand{\laa}{\mathfrak l}
\newcommand{\ww}{\mathfrak w}

\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\radU}{\operatorname{R}_{\rm u}}
\numberwithin{equation}{section}
\title[Minimum matrix size for simultaneous recovery]{CGI 82 --- Minimum Matrix Size for Recovering\\
Several Triangular Representations\\ and Additive Data}
\author{Rui Hao}
\date{}
\begin{document}
\begin{abstract}
We determine the minimum size of a matrix representation that
simultaneously recovers several upper triangular representations and
an additive homomorphism. We allow a complex constructible recovery
relation with finite output fibres. Under individual closure and
spectral separation hypotheses, a forest of eigenvalue paths accounts
for the triangular factors. The remaining dimensions carry the additive
data. For two transports and nine winding numbers on the plane
punctured at the Gaussian integers, the minimum size is $11$ from
the input alone and $10$ with access to its complex conjugate.
The lower bounds use a sharp estimate for Lie subalgebras of the
strictly upper triangular $m$ by $m$ matrices. Their abelian quotients
have dimension at most $\lfloor m^2/4\rfloor$. We classify all cases
of equality, including the noncommutative ones.
\end{abstract}
\maketitle
\begin{center}
\small This is the eighty-second paper in the series \emph{Complex Geometry of Integers}.
\end{center}

\section{Two dimension problems}

\subsection*{Eleven dimensions or ten}
On the plane punctured at the Gaussian integers, record two upper
triangular transports of sizes $3$ and $4$ along a based loop, together
with its winding numbers about nine marked points. Concatenating
loops multiplies the transports and adds the winding numbers. We seek
a single matrix representation whose entries determine all these data
up to finitely many possibilities by complex algebraic conditions.

For the fifteen punctures marked in Section~\ref{sec:equality}, the
smallest possible matrix has size $11$ if we read $A$ alone, and
size $10$ if we may also read $\overline A$. Both sizes allow unique
linear recovery. The two transports contribute $(3-1)+(4-1)=5$
dimensions. With $A$ alone the nine winding numbers occupy a
$3\times3$ rectangle, costing six more dimensions. With conjugation
we can use a $2\times3$ rectangle, costing five. Indeed, writing
$z=x+iy$ for two winding numbers gives
\[
        x=(z+\bar z)/2,\qquad y=(z-\bar z)/(2i).
\]
Four such pairs and the ninth number use only five entries.
Theorem~\ref{th:recover} proves optimality even when the decoder may
return several candidates. The lower bound rests on the following
extremal problem.

\subsection*{Abelian quotients}

Work over $\C$. Let $\uu_m$ be the Lie algebra of strictly upper
triangular matrices and $U_m=I+\uu_m$. For a Lie algebra $\laa$ put
\[
 a(\laa)=\dim\laa/[\laa,\laa],\qquad f(m)=\lfloor m^2/4\rfloor.
\]
For positive integers $a_1,\ldots,a_t$ with sum $m$, let
$\uu(a_1,\ldots,a_t)$ consist of all matrices supported strictly
above the block diagonal in that order. Two integers are balanced
if their difference has absolute value at most one.

\begin{theorem}\label{th:ext}
For $m\ge2$ every Lie subalgebra $\laa\subseteq\uu_m$ satisfies
$a(\laa)\le f(m)$. Equality holds exactly in the following cases.
\begin{enumerate}
\item $\laa=\uu(a,b)$ with $a,b$ balanced.
\item $\laa=\uu(a,b,c)$ with $b,a+c$ balanced.
\item $m=3$ and $\laa=\Span\{E_{12}+\lambda E_{23},E_{13}\}$
for some $\lambda\in\C^\times$.
\end{enumerate}
These descriptions use the given upper triangular coordinates.
For $m=1$ the zero algebra attains $f(1)=0$.
\end{theorem}

The Schur--Jacobson bound for commuting matrices
\cite{Jacobson} gives the value $f(m)$ for abelian nilpotent matrix
spaces after accounting for the scalar identity. For related classifications of elementary subalgebras in positive
characteristic see \cite{CFP}. Theorem~\ref{th:ext} optimizes over quotients of arbitrary subalgebras. For example,
$\uu(2,4,2)$ has dimension $20$, derived dimension $4$ and abelian
quotient dimension $16$. The proof uses diagonal degenerations and
the equality case of Mantel's bound. It also recovers the original
algebra from the collection of all its diagonal degenerations.

\subsection*{Simultaneous recovery}
The second problem concerns representations of an abstract group
$\Gamma$. Suppose we want to recover several upper triangular
representations $\rho_i$ of sizes $q_i\ge2$ together with an additive
homomorphism $x:\Gamma\to\C^p$. A single input representation
$A:\Gamma\to\GL_r(\C)$ may be chosen freely. The output must belong
to a finite set specified algebraically by the input. We allow a
second version in which $\overline{A}$ is available at no extra cost
in $r$.

Write
\[
 Q=\sum_{i=1}^s(q_i-1),\quad
 d_{\C}=\dim_{\C}\Span_{\C}x(\Gamma),\quad
 d_{\R}=\dim_{\R}\Span_{\R}x(\Gamma).
\]
Set $b(0)=1$ and $b(e)=\lceil2\sqrt e\rceil$ for positive integers $e$.
Our second result, Theorem~\ref{th:recover}, gives the two minimum sizes
\begin{equation}\label{eq:sizes}
        Q+b(d_{\C}),\qquad Q+b(\lceil d_{\R}/2\rceil)
\end{equation}
under explicit hypotheses on the triangular representations.
The lower bounds allow algebraic quotients of subgroups of the input
group. The upper bounds use entrywise recovery and a shared first
basis vector. Section~\ref{sec:equality} determines the zero-weight
Lie algebra in the cases where the additive dimension fills the
available bound exactly.

The problem is related to faithful representations of small dimension.
For instance, Rojas \cite{Rojas} determines the minimum faithful and
nilrepresentation dimensions for a Heisenberg Lie algebra with an
abelian factor. In our problem the diagonal action can increase the
required dimension, even for a single triangular factor of size three.
We give a concrete comparison in Section~\ref{sec:equality}.

In the Complex Geometry of Integers series, \cite{CGI46} determines
minimum dimensions for orthogonal realizations of monodromy
representations. Paper~\cite{CGI77} recovers words from matrix
products observed in a common unknown basis. Here the encoder chooses
one representation and the decoder reads its entries in fixed
coordinates. Loops that give the same prescribed outputs need
not be distinguished.

\section{Proof of the extremal classification}

\subsection*{Initial matrix units}
Choose integers $t_1,\ldots,t_m$ such that all differences $t_i-t_j$,
$i<j$, are distinct. Order the matrix units by increasing difference.
Use reduced row echelon form on a basis of $\laa$ in these coordinates.
Conjugate by $\diag(z^{t_1},\ldots,z^{t_m})$ and divide each basis
vector by the power of $z$ corresponding to its pivot. As $z\to0$
the vectors converge to their pivot units. Their limit span $\laa_0$
is a Lie algebra. Indeed, the coefficients of any bracket in the moving
basis are its pivot entries and therefore converge. Rank cannot increase
in this limit, so
\begin{equation}\label{eq:deg}
 \dim\laa_0=\dim\laa,\quad
 \dim[\laa_0,\laa_0]\le\dim[\laa,\laa],\quad
 a(\laa_0)\ge a(\laa).
\end{equation}
We may prescribe strict inequalities on the differences by first using
real $t_i$, perturbing generically, and then taking a rational choice
and clearing denominators.

Write $i\prec j$ if $E_{ij}$ is a pivot. This is a strict partial order,
since $[E_{ij},E_{jk}]=E_{ik}$. Its noncover relations correspond
exactly to the basis units of $[\laa_0,\laa_0]$. Thus $a(\laa_0)$
counts edges in the undirected cover graph. This graph is triangle-free.
A triangle-free graph on $m$ vertices with maximum degree $k$ has at
most $k(m-k)$ edges. Indeed, the neighbours of a vertex of degree $k$
form an independent set, and summing degrees outside that set counts
every edge at least once. Equality at $f(m)$ forces the complement of
the independent set to be independent too, and every vertex
in the complement must meet all $k$ neighbours. This gives the balanced
complete bipartite graph.

\subsection*{The possible limits}
Assume $a(\laa)=f(m)$. Every choice above attains equality in
\eqref{eq:deg}. Colour the ordered indices by their two parts in the
complete bipartite graph. There cannot be four successive runs of
alternating colours. One index from each run would give a chain of
three covers with a cover joining its endpoints. There are therefore
two or three runs. The order is the transitive closure of its covers,
so $\laa_0$ is precisely $\uu(a,b)$ or $\uu(a,b,c)$ as in
Theorem~\ref{th:ext}. In the latter case its derived algebra is the
full $(1,3)$ block.

Two observations will let us pass back to $\laa$.
First, every coordinate that is nonzero somewhere on $\laa$ is a pivot
for some choice of weights. Weights of either sign are allowed. Make $t_i$ uniquely smallest and $t_j$
uniquely largest for the desired coordinate $ij$.
Second, if two coordinate functionals at positions $(i,i+1)$ and
$(j,j+1)$ are independent on $\laa$, they can both be forced to be
pivots. Give the successive differences $t_k-t_{k+1}$ positive values,
the two selected ones close to one and all others greater than three.
After a small perturbation the selected two are the first two positions
in the order.

\subsection*{Nonzero derived algebra}
Put $e=\dim\laa-f(m)>0$. Every limit has three runs with $ac=e$.
The only positions on the first superdiagonal in its support have
indices $a$ and $m-c$. The first index is at most $\lfloor m/2\rfloor$
and the second is larger, by balance and positivity of $a,c$.
Either index determines the other, since the product $ac$ is fixed.
Thus different feasible pairs of indices are disjoint.

Choose one limit and denote its two boundary functionals by $l_1,l_2$.
They are independent on $\laa$, as they are pivots. Any nonzero
first-superdiagonal functional at another position would be independent
of at least one of $l_1,l_2$. The second observation would give a
feasible pair meeting the original pair in one index, a contradiction.
Every limit therefore has the same two boundaries. The first observation
forces all of $\laa$ to be supported on that three-block pattern.
Equality of dimensions proves that it is the full pattern.

\subsection*{Zero derived algebra}
If $e=0$, all limits have two runs. For even $m$ there is just one
balanced cut and the first observation finishes the proof.
For $m=2p+1$ the union of the two patterns consists of matrices
\[
                \begin{pmatrix}
                0&v&Z\\0&0&w\\0&0&0
                \end{pmatrix}
\]
with block sizes $p,1,p$. Here $v$ is a column and $w$ a row.
The projection to $(v,w)$ has dimension at least
$f(m)-p^2=p$. Commutativity gives $vw'=v'w$ for any two projected
pairs. If one pair has both components nonzero, this identity forces
all pairs to be scalar multiples of it. Thus $p=1$, giving the third
case in the theorem. Otherwise one component vanishes identically
by linearity, giving a full balanced rectangle. Conversely, the
displayed algebras all attain the bound by direct computation.
This proves Theorem~\ref{th:ext}.

\begin{corollary}\label{cor:sum}
If $\laa\subseteq\bigoplus_{i=1}^t\uu_{m_i}$, then
$a(\laa)\le\sum_i f(m_i)$. At equality $\laa$ is the direct sum
of extremizers in the individual blocks.
\end{corollary}
\begin{proof}
Project away the last block, writing $L$ for the image and $N$ for
the kernel. Then
\[
 a(\laa)=a(L)+\dim N/(N\cap[\laa,\laa])\le a(L)+a(N).
\]
Induction proves the bound. At equality $a(N)=f(m_t)$ and
$N\cap[\laa,\laa]=[N,N]$. Any last component $Y$ of an element of
$\laa$ satisfies $[Y,N]\subseteq[N,N]$. If $Y\notin N$, the subalgebra
$N+\C Y$ would have abelianization dimension $f(m_t)+1$. Thus every
last component belongs to $N$, giving a direct sum. Apply induction
to $L$.
\end{proof}

\section{The recovery problem}

Let $B_q^1$ be the group of invertible upper triangular complex matrices
with first diagonal entry one. Fix $s\ge1$ homomorphisms
$\rho_i:\Gamma\to B^1_{q_i}$ and $x:\Gamma\to\C^p$ as above.
A representation $A$ admits \emph{finite recovery} if a complex
constructible relation contains
\[
          \big(A(\gamma),\rho_1(\gamma),\ldots,\rho_s(\gamma),x(\gamma)\big)
          \qquad(\gamma\in\Gamma)
\]
and has finite output fibres at every actual input. Constructible means
a finite union of locally closed algebraic sets. For \emph{recovery
with conjugation} replace the input by $(A(\gamma),\overline{A(\gamma)})$.
We count the size of $A$ once in either problem. The minimum is sought
over all representations of the abstract group. There is no assumption
that $A$ factors through the given homomorphisms.

Assume that the Zariski closure of each $\rho_i(\Gamma)$ contains $U_{q_i}$.
Choose one $\gamma_0\in\Gamma$ and write
\[
 (\lambda_{i,1},\ldots,\lambda_{i,q_i})=\diag\rho_i(\gamma_0),\qquad
 \alpha_{i,j}=\lambda_{i,j}/\lambda_{i,j+1}\quad(1\le j<q_i),
\]
where $\diag$ here lists the diagonal entries.
For each $i$ choose a binary bracketing of $1,\ldots,q_i-1$
in that order. Let $\mathcal W_i$ consist of the orders obtained
by interchanging the two children at any collection of internal nodes.
For a single leaf use the given order. Let $D_i$ consist of
products of the $\alpha_{i,j}$ over all nonempty consecutive segments
of all orders in $\mathcal W_i$. Define
\[
 E_i=D_i\cup D_i^{-1},\qquad E_i^+=E_i\cup\overline{E_i}.
\]
The bar denotes complex conjugation.
We say the sets $S_i$ satisfy spectral separation when
\begin{equation}\label{eq:separate}
  \prod_{i\in I} z_i\ne1\qquad
   (\varnothing\ne I\subseteq\{1,\ldots,s\},\quad z_i\in S_i).
\end{equation}

\begin{theorem}\label{th:recover}
Under the individual Zariski closure hypotheses above, the least size
for finite recovery under \eqref{eq:separate} with $S_i=E_i$ is
$Q+b(d_{\C})$. The least size for recovery with conjugation under
\eqref{eq:separate} with $S_i=E_i^+$ is $Q+b(\lceil d_{\R}/2\rceil)$.
Both minima are attained by single-valued linear decoding in the
allowed input entries.
\end{theorem}

For one factor, strict decrease of the moduli of the diagonal entries
suffices. For several factors one may take all adjacent ratios in
factor $i$ equal to a prime $p_i$, using distinct primes for different
factors. The hypotheses concern just one group element and the
individual closures. There is no joint density hypothesis on the
additive and triangular outputs.

\subsection*{The input construction}
In the first problem choose a complex basis of the span of $x(\Gamma)$.
In the second choose a real basis of its real span and combine the real
coordinates in pairs as $u+iv$, padding by zero if needed. Write $e$
for the resulting number of complex coordinates. For $e>0$ let
$m=b(e)$ and $a=\lfloor m/2\rfloor$. Put the coordinates into a fixed
$a$ by $m-a$ rectangle $Z$, filling unused slots with zeros.
Write
\[
 \rho_i=\begin{pmatrix}1&u_i\\0&B_i\end{pmatrix},\qquad
 B=\diag(B_1,\ldots,B_s),\qquad u=(u_1,\ldots,u_s).
\]
With $e_1$ the first column of the identity of size $a$, take
\begin{equation}\label{eq:construction}
 A=\begin{pmatrix}
        I_a & e_1u & Z\\
        0   & B    & 0\\
        0   & 0    & I_{m-a}
    \end{pmatrix}.
\end{equation}
Block multiplication gives the required representation. For $e=0$
use just the first two block rows and columns with $a=1$.
The triangular matrices are read from the indicated rows and blocks,
including their common entry one. In the second problem the conjugate
entries split each packed pair. This proves the upper bounds.

\section{Algebraic lifting and the spectral lower bound}

We use standard facts about complex linear algebraic groups
\cite{Milne}, including closed images of homomorphisms, functorial
Jordan decomposition and the unipotent radical of a connected group.
We give the reduction to Lie algebras since the recovery relation
can have several values and need not itself be a homomorphism.

\begin{lemma}\label{lem:lift}
Put $h=1$ in the first problem and $h=2$ in the second. There is a
Lie subalgebra $\ww\subseteq\bigoplus_{\nu=1}^h\mathfrak{gl}_r(\C)$
consisting of nilpotent matrices with the following properties.
\begin{enumerate}
\item A semisimple tuple $S$ normalizes $\ww$ and its first component
is the semisimple part of $A(\gamma_0)$. Its second component, if
present, is the conjugate of its first.
\item There are $\Ad S$-equivariant Lie algebra surjections from
$\ww$ onto each $\uu_{q_i}$, with the diagonal action by the
$\lambda_{i,j}$, and onto a trivial module with zero bracket of
dimension $D=d_{\C}$ or $D=d_{\R}$, respectively.
\end{enumerate}
\end{lemma}

\begin{proof}
In the conjugate problem append $\bar x$ to the output. Conjugating
the defining relation and swapping the two input factors gives a
constructible relation with finite fibres for $\bar x$ as well. Here
one may project away the other conjugated outputs by Chevalley's
theorem. Intersecting the two requirements retains finite fibres.

The Zariski closure of an additive subgroup of a complex vector
space is its complex span. Indeed, the integer multiples of each
element are dense in its line in the Zariski topology. For the pairs
$(x,\bar x)$ this span has complex dimension $d_{\R}$. If $v_j$ form
a real basis of the real span, a complex relation on
$(v_j,\bar v_j)$ also holds with the coefficients conjugated, by
conjugation and exchange of components. Its real and imaginary parts
therefore give two real relations on the $v_j$.

Let $K$ be the Zariski closure of the joint image of the inputs and
outputs, a linear algebraic group. Projection $p$ to the input has
finite kernel. To see this, intersect the recovery relation with
$K^\circ$. This constructible set is dense there since $K^\circ$ is
open in $K$ and the actual image is dense. It contains a nonempty
relative open subset. Choose an actual joint point in that open
set. If $(\ker p)^\circ$ had positive dimension, the coset through
this point would meet the open set in infinitely many points with
the same actual input. This contradicts finite recovery. Thus $dp$
is injective in characteristic zero. The argument does not require
finite fibres after taking the closure of the relation.

Let $W=\radU(K^\circ)$. For each projection onto an output closure
$G$, the image of $K^\circ$ is $G^\circ$ and the image of $W$ is
$\radU(G^\circ)$. Indeed the image of $W$ is connected, unipotent
and normal, and the quotient by it is an image of the connected
reductive group $K^\circ/W$, hence reductive. For a triangular
output the radical is $U_{q_i}$ by the closure hypothesis and the
diagonal quotient. For the additive output it is the full span.
Differentiating these surjections and identifying $\Lie W$ with
its image under $dp$ gives the required $\ww$.

Take the semisimple part of the actual joint element at $\gamma_0$.
It normalizes $W$, which is characteristic in $K^\circ$.
Its input projection gives $S$ by Jordan decomposition. In each
triangular output the eigenvalues are distinct by \eqref{eq:separate}
applied to the original order. An upper triangular change of basis
diagonalizes that output and preserves $U_{q_i}$. The additive action
is trivial. This proves equivariance.
\end{proof}

\begin{lemma}\label{lem:forest}
The first component of $S$ has at least $Q+1$ distinct eigenvalues.
\end{lemma}
\begin{proof}
For each $i$ lift $E_{j,j+1}$ in the $i$th target to an eigenvector
$V_{i,j}\in\ww$ of $\Ad S$ with eigenvalue $\alpha_{i,j}$.
This is possible by semisimplicity and Lemma~\ref{lem:lift}.
Use the chosen bracketing on $V_{i,1},\ldots,V_{i,q_i-1}$.
Its projection is $E_{1,q_i}$, by induction on consecutive subintervals.
For $q_i=2$ the bracket consists of the one lift. In some input
component the bracket is nonzero. Expanding it produces a nonzero
matrix product in an order from $\mathcal W_i$.

Apply this product to an eigenvector on which it is nonzero.
Each successive factor, working from right to left, multiplies the
current eigenvalue by its $\alpha_{i,j}$. We obtain a path of $q_i$
eigenvalues. Their pairwise ratios belong to $E_i$ by the segment
definition, so no vertex repeats. If the path is in the second
component, conjugate its vertices to bring it into the spectrum of
the first. Pairwise ratios then belong to $E_i^+$.

Form a bipartite incidence graph whose left vertices are the $s$
factors and whose right vertices are the distinct eigenvalues used by
these paths in the first spectrum. Join a factor to every vertex
of its path. A simple cycle would give two distinct neighbouring
eigenvalues at each of a set of distinct factors. Taking their
successive ratios around the cycle yields a product equal to one,
contrary to \eqref{eq:separate}. The graph is a forest. It has
$Q+s$ edges, so it must have at least $Q+1$ right vertices.
\end{proof}

\begin{proof}[Lower bounds in Theorem~\ref{th:recover}]
Let $m_1,\ldots,m_t$ be the eigenvalue multiplicities of the first
component of $S$. In the conjugate problem the second has the same
multiplicity list. The fixed Lie subalgebra
\[
 \ww_1=\{Y\in\ww:\Ad(S)Y=Y\}
\]
maps onto the additive output of dimension $D$, by semisimplicity
and equivariance. It preserves each eigenspace in each input
component. Engel's theorem applied separately on these spaces gives
an inclusion
\[
          \ww_1\ \subseteq\
          \bigoplus_{\nu=1}^h\bigoplus_{j=1}^t\uu_{m_j}
\]
after choosing bases. Even coincident eigenvalues in two components
do not give any off-diagonal maps between those components.
Corollary~\ref{cor:sum} and Lemma~\ref{lem:forest} give
\begin{equation}\label{eq:bound}
 D\le a(\ww_1)\le h\sum_j f(m_j)
      \le h f(r-t+1)\le h f(r-Q).
\end{equation}
Indeed $f(l)-f(l-1)=\lfloor l/2\rfloor$ is nondecreasing, so moving
all but one dimension of each smaller part to a largest part maximizes
the sum. Since $t\ge Q+1$, even $D=0$ requires $r\ge Q+1$.
For $D>0$ inversion of \eqref{eq:bound} gives exactly
\eqref{eq:sizes}.
\end{proof}

\section{Equality and examples}\label{sec:equality}

\begin{proposition}\label{prop:rigid}
Suppose $D=h f(m)$ for $m\ge4$ and a representation of minimum size
$r=Q+m$ is used. Then the incidence graph in Lemma~\ref{lem:forest}
is a tree containing all eigenvalues of the first component of $S$.
The eigenvalue multiplicities in each input component are
$m,1,\ldots,1$. In the respective eigenspaces of dimension $m$,
the fixed algebra $\ww_1$ is the direct sum of $h$ full two-block
or three-block algebras of Theorem~\ref{th:ext}, in suitable bases.
Its abelianization maps isomorphically onto the additive output.
\end{proposition}

\begin{proof}
Equality holds throughout \eqref{eq:bound}, so $t=Q+1$.
The edge count proves connectedness and shows all eigenvalues are used.
For parts $u\ge v\ge2$ the inequality
\[
                   f(u+v-1)\ge f(u)+f(v)
\]
is strict unless $u=v=2$. This follows by comparing the increments
of $f$ at $u+1,\ldots,u+v-1$ with those at $2,\ldots,v$.
If two parts exceed one, either a strict increase is possible directly,
or all nonsingleton parts equal two. In the latter case there must
be at least three such parts since $m\ge4$, and after combining two
of them the next increase is strict. The multiplicities are therefore
as asserted. Apply Corollary~\ref{cor:sum} and equality at the first
step of \eqref{eq:bound}.
\end{proof}

\subsection*{Fifteen marked Gaussian integer punctures}\label{sec:examples}
Let $P=\{0,1,\ldots,14\}\subset\mathbb Z[i]$ and fix a base point in
$X=\C\setminus\mathbb Z[i]$. The inclusion $X\hookrightarrow\C\setminus P$
induces a surjection on fundamental groups. Indeed, standard based
meridians for $P$ have compact images and can be perturbed, relative
to the base point, to miss the other locally finite punctures.
The target is free on fifteen positively oriented meridians
$\gamma_0,\ldots,\gamma_{14}$. We specify the outputs on this free
group and pull them back to $\Gamma=\pi_1(X)$. We multiply matrices
in traversal order.

Put $T_{jk}=I+E_{jk}$ in the indicated size, let $e_k$ denote the
$k$th coordinate vector in $\C^9$, and set
\[
 H_2=\diag(1,1/2,1/4),\qquad
 H_3=\diag(1,1/3,1/9,1/27).
\]
The output homomorphisms are given by the following table.
\[
\begin{array}{c|ccc}
 \text{meridian}&\rho_1&\rho_2& x\\ \hline
 \gamma_0 & H_2 & H_3 &0\\
 \gamma_j\ (1\le j\le2) & T_{j,j+1} & I_4 &0\\
 \gamma_{2+j}\ (1\le j\le3) & I_3 & T_{j,j+1} &0\\
 \gamma_{5+k}\ (1\le k\le9)& I_3 & I_4 & e_k
\end{array}
\]
Thus $x$ records the winding numbers about $6,\ldots,14$. Order
matters even when these nine numbers agree. For example,
\[
 \rho_1(\gamma_1\gamma_2)-\rho_1(\gamma_2\gamma_1)
 =T_{12}T_{23}-T_{23}T_{12}=E_{13}.
\]
Both loops have zero recorded winding vector.

\begin{corollary}\label{cor:punctures}
For these outputs the minimum size for finite recovery is $11$
from $A$ and $10$ from $(A,\overline A)$. In the first case every
optimal representation has eigenvalue multiplicities
$6,1,1,1,1,1$ at a lift of $\gamma_0$.
\end{corollary}

\begin{proof}
The powers $T_{j,j+1}^n=I+nE_{j,j+1}$ are Zariski dense in the
corresponding one-parameter subgroups. These adjacent subgroups
generate $U_3$ and $U_4$ in the respective factors by elementary
commutators. At $\gamma_0$ the adjacent ratios are $2$ in the
first factor and $3$ in the second. Every product tested in
\eqref{eq:separate}, with or without conjugation, is $2^a3^b$
with integers $|a|\le2$, $|b|\le3$ not both zero. Unique
factorization excludes the value one.

Here $Q=5$ and $x(\Gamma)=\mathbb Z^9$, so $d_{\C}=d_{\R}=9$.
With $m=r-5$, the bounds for the two problems are $9\le f(m)$
and $9\le 2f(m)$, respectively. Since
\[
 f(4)=4,\qquad f(5)=6,\qquad f(6)=9,
\]
the least possible $m$ is $6$ or $5$. The construction
\eqref{eq:construction} attains both bounds using the rectangles
in the opening example. In the first case $9=f(6)$, so
Proposition~\ref{prop:rigid} gives the stated multiplicities.
\end{proof}

\subsection*{Dependence on the real span}
For a single size-three factor, adjacent ratios both equal to
$\exp(1)$ and nine real additive generators give sizes $8$ and $7$.
If the nine real generators are replaced by a real basis of $\C^9$,
the complex span stays the same and the second minimum increases to
$8$. The distinction depends on the real span of the data.

\subsection*{A spectral test with a resonance}
With one size-seven factor use adjacent ratios
\[
              2,\ 3,\ 5,\ 7,\ 1/10,\ 11
\]
and the bracketing $[[1,2],[[3,4],[5,6]]]$. The only nonempty
subset with product one is $\{1,3,5\}$. No order from this bracketing
contains it as an interval, since the three pairs $\{1,2\}$, $\{3,4\}$ and $\{5,6\}$
each stay adjacent and an interval can cut at most two pairs. Thus the
test allows some resonances. It also works with unit-modulus ratios,
for instance equal copies of a single complex number of infinite
order in one factor.

\subsection*{Two limits of the formula}
If two output representations are identical, each can have a dense
unipotent part and strictly decreasing diagonal moduli. With no additive
data one copy already recovers both. The individual spectral tests
alone do not give the sum $Q$.

The diagonal action also matters for a single factor. Take
$\Gamma=U_3\times\C^3$ with its coordinate projections. Write an
element of $U_3$ by entries $a,b,c$ at $12,23,13$, respectively.
The five-dimensional representation
\[
      \begin{pmatrix}
           I_2 & e_1 a & Z\\
            0 & 1 & b e_1^{\mathsf T}\\
            0 & 0 & I_2
      \end{pmatrix},
      \qquad
      Z=\begin{pmatrix}c&x_1\\ x_2&x_3\end{pmatrix}
\]
recovers every entry. The only cross term in the rectangle is
$ab'$ in its first position. This agrees with the size of the faithful
nilrepresentation in \cite{Rojas}. Formula \eqref{eq:sizes} for the first
problem with a separating diagonal element would require six dimensions.
Thus removing the spectral hypothesis changes the problem even if
the full unitriangular subgroup is present.

\section*{Reproducibility}
Run \texttt{python3 -B verify.py} in \texttt{anc/} with SymPy installed.
The first script checks small matrix patterns, a finite-field example,
the numerical bounds, bracket orders and $1{,}000$ products.
The second checks the spectral ratios and all $900$ ordered products
of two signed meridians for each decoding rule, including recovery of
the nine winding numbers. Both outputs are compared with the supplied
logs. These finite computations illustrate the constructions.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on simultaneous recovery of triangular representations and additive data in the Complex Geometry of Integers program. He requested the opening comparison of sizes 11 and 10 and the explicit realization using fifteen Gaussian integer punctures.

OpenAI's ChatGPT and Codex assisted with mathematical development, including the extremal classification, the spectral argument and the example on the punctured plane. They also assisted with literature review, proof checks, verification programs and manuscript preparation. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}